\documentclass[11pt]{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdfstartview=FitH,pdftitle={Packing and the Second-Order Term in Factorial Decomposition},pdfauthor={C. M. Hong}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\B}{\mathcal B}
\newcommand{\ex}{\mathcal E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\R}{\mathbb R}

\title[Packing and the Second-Order Term in Factorial Decomposition]{Packing and the Second-Order Term in the\\ Erd\H{o}s--Graham Factorial Decomposition Problem}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026\quad\textnormal{DOI}\enspace\href{https://doi.org/10.5281/zenodo.25699859}{10.5281/zenodo.25699859}}
\begin{document}
\begin{abstract}
We disprove a conjecture of Alexeev, Conway, Rosenfeld, Sutherland, Tao, Uhr and Ventullo on the second-order term in the Erd\H{o}s--Graham factorial decomposition problem. Let $t(N)$ be the largest possible minimum of $N$ positive integers with product $N!$, and put $L=\log N$. The authors proved that $t(N)/N$ begins with $1/e-c_0/L$ and conjectured that the next term is $-c_1/L^2$, with $c_1\simeq0.755548086$. We prove
\[
 \frac{t(N)}N=\frac1e-\frac{c_0}L-\frac{d_*+o(1)}{L^2},
 \qquad d_*=c_1-ec_0^2\simeq0.503642370.
\]
The quadratic term in $-\log(1-h)$ is $+h^2/2$. The opposite sign in the derivation of the upper bound leads to a second-order coefficient too large by $ec_0^2$. To prove that the larger minimum is attainable, we construct factorizations whose logarithmic cost matches the lower bound forced by large primes to within $O_A(N/L^A)$ for every fixed $A>0$. Thus $t(N)/N$ exceeds the proposed upper bound by $(ec_0^2+o(1))/L^2$. Averaging gives a separate elementary disproof without the prime number theorem. Lean verifies the packing theorem and both applications.
\end{abstract}
\maketitle
\section{Introduction}
Put $L=\log N$. We refer to the preprint of 3 April 2026 by the seven authors named above as Alexeev--Tao \cite{AC}. They proved $t(N)/N=1/e-c_0/L+O(L^{-1-c})$ for some $c>0$, answering a question of Erd\H{o}s and Graham \cite[p.~75]{EG}. See also \cite[B22]{Guy} and \href{https://www.erdosproblems.com/391}{Erd\H{o}s Problem 391}. Proposition~5.2 of Alexeev--Tao gives an upper bound with an additional term $-(c_1+o(1))/L^2$. The authors explicitly conjecture equality on page~25, immediately after the proposition. Remark~1.5, read separately, asks whether the same expression gives a lower bound. Our result implies that lower bound and rules out equality. See also \cite{Tao}.

\begin{thm}\label{main}
With $c_0,c_1$ defined by the formulas in \cite[(1.6), (5.2)--(5.4)]{AC}, one has
\[
 \frac{t(N)}{N}=\frac1e-\frac{c_0}{L}-\frac{d_*+o(1)}{L^2},
 \qquad d_*=c_1-ec_0^2<c_1.
\]
\end{thm}
To our knowledge, this is the first complete proof of Theorem~\ref{main} verified in Lean.

The main construction is Theorem~\ref{packing}. It gives the optimal factor count to every fixed inverse-logarithmic order, and hence a finite approximation to $t(N)$ of the same precision (Corollary~\ref{last}).

There are two ways to use the packing theorem. For the disproof alone, Section~\ref{sec:elementary} averages over $N$. For a fixed prime $p$, the factor $1/(N(N+1))$ is exactly the length of the interval $(p/(N+1),p/N]$ divided by $p$. This converts the sum over $N$ into an integral and leaves only an elementary upper bound on a sum over primes. For the pointwise asymptotic, Section~\ref{sec:line} instead estimates the prime sum directly using the zeta function.

We build on the approximate factorizations of \cite[Sections 7--10]{AC}. Keeping $W-1$ copies prevents overuse before rounding. The restriction to powers of $2$ and $3$ in \cite[Appendix A]{AC} leads to a question about the irrationality measure of $\log 3/\log 2$. We avoid that restriction. Exchanging $b(b+2)$ for $(b+1)^2$ changes the logarithm by $\log(1+1/(b(b+2)))$. Lemma~\ref{adjust} gives changes of order $b^{-j}$ for any fixed $j$, and Lemma~\ref{balance} controls their simultaneous demand for primes.

\section{Comparison with Proposition 5.2 of Alexeev--Tao}\label{sec:compare}
All page and equation numbers in the table refer to the preprint of 3 April 2026 \cite{AC}. The first two rows concern the trial value used in the proof of Proposition~5.2. The second row gives the coefficient of $N/L^2$ in $\log N!-N\log t$, omitting $o(1)$ on both sides.

\begin{center}
\setlength{\tabcolsep}{0pt}
\newcommand{\locrow}[1]{\multicolumn{2}{@{}l@{}}{\small\itshape #1}\\[4pt]}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cc@{}}
\toprule
\makebox[.49\linewidth]{\textbf{Alexeev--Tao (3 April 2026)}}&
\makebox[.49\linewidth]{\textbf{Correction}}\\
\midrule
\locrow{Trial threshold, p.~25, first display of the proof}
$\displaystyle t=\frac1e-\frac{c_0}{L}-\frac{c_1-\varepsilon}{L^2}$&
$\displaystyle t=N\left(\frac1e-\frac{c_0}{L}-\frac{c_1-\varepsilon}{L^2}\right)$\\
\addlinespace[8pt]
\locrow{Quadratic term, p.~26, display immediately before (5.5)}
$\displaystyle ec_1-\tfrac12 e^2c_0^2-e\varepsilon$&
$\displaystyle ec_1+\tfrac12 e^2c_0^2-e\varepsilon$\\
\addlinespace[8pt]
\locrow{Second-order coefficient, p.~25, (5.4) and the conjecture following it}
$\displaystyle c_1=c'_1+c_0c''_1-\tfrac12 ec_0^2$&
$\displaystyle d_*=c'_1+c_0c''_1-\tfrac32 ec_0^2$\\[3pt]
$ c_1\simeq 0.755548086 $ & $ d_*\simeq 0.503642370 $\\
\addlinespace[8pt]
\locrow{Upper bound, p.~25, Proposition~5.2, with equality conjectured below (5.4)}
$\displaystyle \frac{t(N)}N\le\frac1e-\frac{c_0}L-\frac{c_1+o(1)}{L^2}$&
$\displaystyle \frac{t(N)}N=\frac1e-\frac{c_0}L-\frac{d_*+o(1)}{L^2}$\\
\addlinespace[8pt]
\locrow{Lower-bound target, p.~48, (10.1), for $0<c<1$}
$\displaystyle t=\frac Ne-\frac{c_0N}L+\frac{N}{L^{1+c}}$&
$\displaystyle t=\frac Ne-\frac{c_0N}L-\frac{N}{L^{1+c}}$\\
\addlinespace[8pt]
\locrow{Numerical value of the integral, p.~25, (5.2)}
$c'_1=0.3702015\ldots$ & $c'_1\simeq 0.370205168$\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{Where the coefficient changes}
Restoring the missing factor $N$ gives $t=(N/e)(1-h)$ with $h=ec_0/L+e(c_1-\varepsilon)/L^2$. Stirling's formula gives
\[
 \frac{\log N!}{N}-\log t=-\log(1-h)+O(L/N)
 =h+\tfrac12 h^2+O(L^{-3}).
\]
Thus the coefficient in the second row increases by $e^2c_0^2$. Since the trial coefficient enters with multiplier $e$, the value that balances the prime sum decreases by $ec_0^2$. The definition of $c_1$ in (5.4) is unchanged. The error lies in using it as the sharp coefficient. The decimal slip in (5.2) is independent of this calculation.

\subsection*{Why the conjecture fails}
Correcting the expansion alone gives a weaker upper bound. To exclude the original one we need a lower bound. The construction in Theorem~\ref{packing} supplies it. In Section~\ref{sec:proof}, \eqref{budget} and \eqref{cross} show that the gap above the conjectured expression is $(ec_0^2+o(1))/L^2$. This leaves the first-order result in \cite[Theorem~1.3(iv)]{AC} unchanged.

We interpret the sign in (10.1) as an error. Indeed, $N/L^{1+c}$ dominates $N/L^2$ when $0<c<1$. Hence Theorem~\ref{main} places $t(N)$ strictly between the two targets for all sufficiently large $N$. Only the smaller target is attainable.

\section{The optimal number of factors}
For $N\ge5$ and real $T\in[N/4,N/2]$, write $M(N,T)$ for the maximum cardinality of a multiset $\B$ of integers at least $T$ whose product divides $N!$. Thus $t(N)\ge T$ exactly when $M(N,T)\ge N$. Indeed we can keep any $N$ entries and multiply one of them by the unused quotient. For any such multiset define
\[
 \ex_T(\B)=\sum_{a\in\B}\log(a/T),\qquad
 S(N,T)=\sum_{p\le N}\fl{N/p}\log\frac{p\cl{T/p}}{T},
\]
where $p$ always denotes a prime. If $U=N!/\prod_{a\in\B}a$, then
\begin{equation}\label{ledger}
 |\B|\log T=\log N!-\ex_T(\B)-\log U.
\end{equation}

\begin{thm}\label{packing}
For every fixed $A>0$, uniformly for $N/4\le T\le N/2$,
\[
 M(N,T)\log T=\log N!-S(N,T)+O_A(NL^{-A}).
\]
\end{thm}
We prove this for integers $A\ge3$, which suffices. Put
\begin{equation}\label{parameters}
 s=\log L,\quad K=\lceil\exp(s^3)\rceil,\quad P=T/K,\quad
 Y=\lceil L^{A+4}\rceil,\quad W=\lceil L^{2A+12}\rceil .
\end{equation}
Take $N$ sufficiently large in terms of $A$. Then $Y<2K<P$, $P>\sqrt N$, $K^2<T$ and $\log K=o(\sqrt L)$. Primes at most $Y$ are reserved. Write $S_{>P}$ for the part of $S$ with $p>P$. The bound $\log(1+u)\le u$ gives
\begin{equation}\label{small}
 0\le S-S_{>P}\le\sum_{p\le P}(N/p)(p/T)\le N/K .
\end{equation}

\subsection*{Upper bound.}
Since $\{N!\}$ is admissible, a maximizing multiset is nonempty. Absorb its unused quotient into one factor as in \cite[Lemma 5.1]{AC}. For an entry $a$ containing just one prime occurrence $p>P$, we have $a\ge p\cl{T/p}$. If it contains $k\ge2$ such occurrences $p_i$, counted with multiplicity, then
\[
 \prod_{i=1}^k\frac{p_i\cl{T/p_i}}{T}
 \le\frac{aK^k}{T^k}\le\frac aT,
\]
since $K^k\le T^{k-1}$. Every $p>P$ occurs $\fl{N/p}$ times. Summing logarithms gives $\ex_T\ge S_{>P}$, so \eqref{ledger} and \eqref{small} prove the upper bound.

\subsection*{Lower bound.}
The task is to use the prime powers in $N!$ with $\ex_T+\log U\le S_{>P}+O_A(NL^{-A})$. We first build a multiset with no reserved primes. We then add all large prime occurrences and finally pack the unused primes. Constants may depend on $A$.
\section{A short interval with the small primes removed}
Call an integer rough if all its prime factors exceed $Y$. Set
\[
 \rho=\prod_{p\le Y}(1-1/p),\qquad H=\frac{N}{W\rho}.
\]
The product over all integers $2,\ldots,Y$ gives $\rho\ge1/Y$, so $H\ll N L^{-A-8}$ and $T+H<2T\le N$. Form $\B_0$ by taking $W$ copies of every rough integer in $(T,T+H]$. We denote by $v_q(\B)$ the exponent of $q$ in the product of a multiset.

\begin{lem}\label{sieve}
We have $|\B_0|\ll N$, $\ex_T(\B_0)\ll N L^{-A-8}$, and
\begin{equation}\label{errors}
 |v_q(\B_0)-v_q(N!)|\le v_q(N!)/W\qquad(Y<q\le P),
\end{equation}
where $q$ is prime.
\end{lem}
\begin{proof}
For any interval $(u,u+h]$ with $u\ge0$, the count of rough integers is
\begin{equation}\label{rough}
 \rho h+O\big(h L^{-D}+\exp(C_A s^2)\big),\qquad D=3A+30.
\end{equation}
Indeed, truncate inclusion--exclusion at two successive orders $r,r+1$, with $r=\lceil C s\rceil$ and $C$ a sufficiently large constant depending on $A$. For an integer divisible by $m>0$ sieving primes the truncated weight at order $r$ is $(-1)^r\binom{m-1}{r}$. The two orders therefore bracket the rough indicator. Each divisor count differs from $h/d$ by at most one, and at most $(1+Y)^{r+1}=\exp(O_A(s^2))$ subsets occur. The absolute tail in the density is bounded by
\[
 \sum_{j\ge r}\frac{(\sum_{p\le Y}1/p)^j}{j!}
 \le \sum_{j\ge r}\frac{(\log Y)^j}{j!}\ll L^{-D},
\]
since $j!\ge(j/e)^j$ and $\sum_{p\le Y}1/p\le\sum_{n=2}^Y1/n\le\log Y\le(A+5)s$. Taking $C\ge 2e(A+5)$ and $C\log 2\ge D$ bounds the tail by $2^{1-r}$.
Applying it to the original interval gives $|\B_0|=N+O(NY L^{-D}+W\exp(C_A s^2))$. Each entry has excess at most $H/T$.

For $q>Y$, divisibility by $q^j$ allows division of the interval by $q^j$ without changing the roughness condition on the quotient. Apply \eqref{rough} for $q^j\le N$ and multiply by $W$. The main term is $W\rho H/q^j=N/q^j$. For $q^j>H$ there is at most one multiple in $(T,T+H]$, so the count with repetitions is either zero or $W$. In particular, if $T+H<q^j\le N$, the count is zero and $N/q^j<4$. The additive error $O(W\exp(C_A s^2))$ covers both cases. Comparing with $\fl{N/q^j}$ in Legendre's formula gives
\[
 |v_q(\B_0)-v_q(N!)|
 \ll \frac{NY L^{-D}}{q-1}+L\big(1+W\exp(C_A s^2)\big).
\]
For $q\le P$, $v_q(N!)\ge N/(2q)$. After division by this lower bound and multiplication by $W$, the error is
\[
 O\big(WY L^{-D}+LW^2\exp(C_A s^2-s^3)\big)=o(1).
\]
This proves \eqref{errors} uniformly in $q$.
\end{proof}

\section{The multipliers of large primes}
\subsection*{A simplification of the lower bound}
Retain $W-1$ copies of each rough integer in $(T,T+H]$. Removing one copy of each integer prevents overuse of every prime $Y<q\le P$ at once, so no prime needs to be replaced inside an existing factor.

For such a prime put $V_q=v_q(N!)$ and let $C_q$ be its exponent in the product of the rough integers in this interval, each taken once. By \eqref{errors}, $|WC_q-V_q|\le V_q/W$ for all sufficiently large $N$. The deficit after removing one copy is
\[
 V_q-(W-1)C_q=\frac{V_q}{W}+
 \left(1-\frac1W\right)(V_q-WC_q).
\]
The second term has absolute value at most $V_q/W$. Hence
\[
 0\le V_q-(W-1)C_q\le \frac{2V_q}{W}.
\]
The finite implication is verified in Lean (\texttt{FactorialSieve.thin\_arithmetic}).

Now delete every entry divisible by a prime $p>P$. Its cofactor is below $2K$, so the deficit bound remains valid for $2K<q\le P$. For $Y<q\le 2K$ deletion can only increase the deficit.

\textit{Filling the deficits.} For each missing copy of a prime $2K<q\le P$ append $q2^{\lceil\log_2(T/q)\rceil}$. There are at most $E:=2\sum_{q\le P}v_q(N!)/W\ll NL/W$ such operations. Each adds at most $\log 2$ in excess and uses $O(L)$ copies of $2$. Leave the smaller deficits for Section~\ref{sec:fill}. Equation~\eqref{ledger} will recover the count regardless of how many entries were deleted.

\textit{Restoring the large primes.} For each $P<p\le N$ we must now include $\fl{N/p}$ occurrences. Write $m=\cl{T/p}\le K$. We use a rounded multiplier
\[
 a(m)=\min\{a\in\mathbb Z_{\ge0}:m\le 2^aY\},\quad
 u(m)=\cl{m/2^{a(m)}},\qquad R(m)=2^{a(m)}u(m).
\]
This is $m$ for $m\le Y$. Otherwise $m>2^{a(m)-1}Y$, so $1\le R(m)/m\le 1+2/Y$. All prime factors of $R(m)$ are reserved. Append $\fl{N/p}$ copies of $pR(m)$.

\begin{lem}\label{reserve}
The appended large-prime entries have total excess at most $S_{>P}+O(N L^{-A-3})$. For each prime $q\le Y$ their total demand for $q$ is $o(N/q)$ uniformly.
\end{lem}
\begin{proof}
Write $w_m=\sum_{P<p\le N,\,\cl{T/p}=m}\fl{N/p}$. We claim
\begin{equation}\label{weights}
 w_m\ll N\log(2K)/(mL)\qquad(1\le m\le K).
\end{equation}
Every such prime satisfies $\log p>L/2$ and $\fl{N/p}\le4m$. For $m\le4$, use $\sum_{p\le N}\log p\le 2N$, the elementary Chebyshev bound. For $m\ge5$ set $v=\fl{T/(m-1)}$, $r=\cl{2T/m^2}$. Then $r\le3T/m^2<p$ and $v-r<p\le v$, so each such prime divides $\binom vr$. For a nonempty group we get
\[
 \#\{p\}\,L/2\le\log\binom vr\le r(1+\log(v/r))\ll (N/m^2)\log(2K),
\]
since $v/r\le m$. This proves \eqref{weights}. The extra excess is at most $(2/Y)\sum w_m\ll N\log^2(2K)/(YL)$.

For $m\le Y$, we have $\sum_{m\le Y}v_q(m)/m\ll\log(2Y)/q$ by summing over powers of $q$. On each level $a(m)=a\ge1$, a given $u(m)=u$ occurs at most $2^a$ times, each with $1/m<2/(2^a Y)$. Consequently
\[
 \sum_{m:\,a(m)=a}\frac{v_q(u(m))}{m}
 \le\frac{2}{Y}\sum_{u\le Y}v_q(u)\le\frac{2}{q-1}.
\]
There are $O(\log(2K))$ levels. For $q=2$ the additional sum $\sum_{m\le K}a(m)/m$ is $O(\log^2(2K))$. By \eqref{weights} the full demand is $O(N\log^3(2K)/(qL))=o(N/q)$.
\end{proof}
\section{Filling the remaining factors}\label{sec:fill}
Call the multiset constructed so far $\B_1$. All primes above $2K$ are in exact balance. There is no overuse at $Y<q\le 2K$. At $q\le Y$ the only uses are those of Lemma~\ref{reserve} and $O(LE)=o(N)$ copies of $2$. Since $v_q(N!)\ge\fl{N/q}$, the unused exponents $r_q=v_q(N!)-v_q(\B_1)$ satisfy
\begin{equation}\label{stocks}
 0\le r_q\le N/(q-1)\quad(q\le2K),\qquad
 r_q\ge N/(2q)\quad(q\le Y).
\end{equation}
Our goal is to consume these exponents with negligible unused logarithmic mass and negligible excess. Set $b=\fl{L^{1/4}}$.

\begin{lem}\label{adjust}
For every prime $q\le2K$ there are integers $k_q\ge1$ and $D_q\ge1$ such that
\begin{align}
 0&\le\log(q^{k_q}D_q/T)\le L^{-A-2},\qquad
 k_q\log q\ge L/2,\label{target}\\
 \log D_q&\ll_A b\log b,\qquad
 p\mid D_q\ \Longrightarrow\ p\le2b\quad(p\text{ prime}).\label{support}
\end{align}
\end{lem}
\begin{proof}
Fix $J=4(A+3)$ and take $N$ large enough that $J\le b$ and $2b\le Y$. For $1\le j\le J$ consider the positive numbers
\[
 \delta_j=\sum_{i=0}^{j}(-1)^{i+1}\binom ji\log(b+i)
 =(j-1)!\int_{[0,1]^j}\frac{\dd x_1\cdots\dd x_j}{(b+x_1+\cdots+x_j)^j}.
\]
The identity follows by iterating the fundamental theorem of calculus. Thus $\delta_j\asymp_J b^{-j}$. Write $\delta_j=\log(V_j/U_j)$ by putting the positive terms in $V_j$ and the negative ones in $U_j$. Both are integers supported on primes at most $b+J\le2b$ and their logarithms are $O_J(\log b)$.

Take $H_0=\lceil C_J b\rceil$ large enough to exceed $(\log 2)/\delta_1$ and every $\delta_{j-1}/\delta_j$ for $2\le j\le J$. Put $D_0=\prod_{j=1}^J U_j^{H_0}$. Choose $k_q$ maximal with $q^{k_q}D_0\le T$, then $a$ maximal with $q^{k_q}D_0 2^a\le T$. When $q=2$, maximality of $k_q$ gives $a=0$. In general $a\log2\le\log q\le\log(2K)$ and $k_q\log q\ge\log T-\log D_0-\log q\ge L/2$.

The remaining logarithmic gap is in $[0,\log2)$. At each level $j<J$, replace as many copies of $U_j$ by $V_j$ as possible without exceeding $T$. The gap is then below $\delta_j$. At level $J$ round up, leaving excess at most $\delta_J=O_J(L^{-A-3})\le L^{-A-2}$ for large $N$. Indeed, putting $\delta_0=\log2$, the incoming gap $g_j$ satisfies $0\le g_j<\delta_{j-1}$. Since $H_0$ is an integer greater than $\delta_{j-1}/\delta_j$, even $\cl{g_j/\delta_j}\le H_0$. Each level has its own reserved copies, so shared prime factors do not obstruct these exchanges. The resulting multiplier $D_q$ obeys \eqref{support} since $\log(2K)=O(s^3)=o(b\log b)$.
\end{proof}

\subsection{Simultaneous use of the prime powers}
Each product in Lemma~\ref{adjust} contains a designated power $q^{k_q}$. Its multiplier $D_q$ can itself use $q$ and other primes. We account for every one of these uses before rounding the numbers of products.

\begin{lem}\label{balance}
There are nonnegative integers $n_q$ for $q\le2K$ such that the product of $n_q$ copies of $q^{k_q}D_q$ over all these primes divides $\prod_{q\le2K}q^{r_q}$. The quotient has logarithm $O(KL)$, and the total excess of the added factors is $O(N L^{-A-2})$.
\end{lem}
\begin{proof}
Let $c_{pq}=v_p(D_q)$, with both indices prime and at most $2K$. Put $z_q=r_q/k_q$. By \eqref{target} and \eqref{stocks},
\begin{equation}\label{sumz}
 Z:=\sum_q z_q\le\frac2L\sum_{q\le2K}r_q\log q
 \le \frac{8N\log(2K)}L .
\end{equation}
To see the last inequality put $X=2K$. For each prime $q\le X$,
$v_q(X!)\ge\fl{X/q}\ge X/(2q)$ and $r_q\le 2N/q$. Hence
\[
 \sum_{q\le X}r_q\log q
 \le \frac{4N}{X}\sum_{q\le X}v_q(X!)\log q
 =\frac{4N}{X}\log X!\le4N\log X.
\]
For $p\le2b\le Y$, \eqref{stocks} gives $r_p\ge N/(4b)$ and \eqref{support} implies
\[
 \sum_q c_{pq}z_q\ll_A b\log b\, Z=o(N/b)
\]
for large $N$, since $b^2\log b\log(2K)=o(L)$. For $p>2b$ the row is zero. In particular the row sum on the left is at most $r_p/2$ for every $p$ once $N$ is large.

On the box $0\le x_q\le z_q$ form the affine map
\[
 F_p(x)=\frac{r_p-\sum_q c_{pq}x_q}{k_p}.
\]
The row bound gives $z_p/2\le F_p(x)\le z_p$. Thus $F$ maps the box into itself and fixes every zero-stock coordinate at zero. On the other coordinates use the norm $\|x\|=\max_{p:z_p>0}|x_p|/z_p$. The row bound and $r_p=k_p z_p$ give
\[
 |F_p(x)-F_p(y)|\le \tfrac12 z_p\|x-y\|.
\]
Iteration therefore converges to a fixed point $x$ with $z/2\le x\le z$. Equivalently, $k_px_p+\sum_q c_{pq}x_q=r_p$ for every prime in the box.

Set $n_q=\fl{x_q}\ge0$. All coefficients are nonnegative, so this rounding leaves a nonnegative integral remainder in every coordinate. Its total logarithmic mass is exactly
\[
 \sum_q (x_q-n_q)\log(q^{k_q}D_q)\ll KL.
\]
This charges at most one whole factor per prime, regardless of the size of its exponent. Finally the excess is at most $ZL^{-A-2}$ by \eqref{target}, which suffices by \eqref{sumz}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{packing}]
Append these factors to $\B_1$. Equation \eqref{ledger} applies, with $\log U\ll KL=o(N L^{-A})$. The excess is at most $S_{>P}+O_A(N L^{-A})$ by Lemmas~\ref{sieve}, \ref{reserve}, \ref{balance} and the $E$ corrections. This gives the lower bound.
\end{proof}
\section{Evaluation of the prime contribution}\label{sec:analytic}
For $x>0$ and $\alpha>0$ put
\[
 f_\alpha(x)=\fl{1/x}\log\!\left(\alpha x\cl{1/(\alpha x)}\right),\qquad
 I(\alpha)=\int_0^1 f_\alpha(x)\dd x,\quad
 J(\alpha)=\int_0^1 f_\alpha(x)\log(1/x)\dd x.
\]
In particular $0\le f_\alpha(x)\le\alpha$ on $(0,1]$. With $g(y)=\log(ey\cl{1/(ey)})$, define
\begin{equation}\label{const}
 c_0=I(e)/e,\quad c'_1=J(e)/e,\quad
 c''_1=\sum_{j\ge1}\frac{g(1/j)}j,\quad
 c_1=c'_1+c_0c''_1-\tfrac12 ec_0^2.
\end{equation}
These expressions converge because $0\le g(y)\le ey$. Also $c_0>0$ since $f_e$ is positive on $(1/2,1)$.

\begin{lem}\label{derivative}
As $h\downarrow0$,
\[
 I(e/(1-h))=ec_0+h(c''_1-ec_0)+o(h),\qquad
 J(e/(1-h))=ec'_1+o(1).
\]
\end{lem}
\begin{proof}
The second limit follows by dominated convergence, since the ceiling is continuous in the parameter except at countably many $x$. For the first, let $u=1/(1-h)$. Expanding the floor into indicators and changing variables gives
\[
 H(u):=u I(eu)=\sum_{j\ge1}\int_0^{u/j} g(y)\dd y.
\]
For $1<u\le2$ the $j$th right difference quotient at $1$ is at most $2e/j^2$. The function $g$ is right continuous, even at each ceiling jump. Hence $H'_+(1)=c''_1$. Multiply the resulting expansion by $1-h$ and use $(1-h)(u-1)=h$.
\end{proof}

\section{A disproof without the prime number theorem}\label{sec:elementary}
To test the eventual upper bound in Proposition~5.2 of \cite{AC}, we average over $N$ and count the contribution of each prime separately. Theorem~\ref{packing} uses Chebyshev's bound. For the average we also need the upper half of Mertens' estimate
\[
 \sum_{p\le X}\frac{\log p}{p}\le\log X+O(1).
\]
Indeed, for integral $X$ we have $X/p\le v_p(X!)+1$. Multiplying by $\log p$ and summing gives at most $\log X!+\sum_{p\le X}\log p\le X\log X+O(X)$ on the right.

\begin{prop}\label{frequent}
For every $d>d_*$ there are arbitrarily large $N$ for which $N!$ is a product of $N$ integers all at least $T_d(N)=N(1/e-c_0/L-d/L^2)$.
\end{prop}
\begin{proof}
Write $a=ec_0$, $b=ec'_1+a(c''_1-a)$ and $r=ed+a^2/2$. Since $r-b=e(d-d_*)>0$, choose $C$ with $b<Ca<r$. Weight the $N$th prime sum by
\[
 \omega_N=\frac{\log N-C}{N(N+1)}.
\]
We first show that for all sufficiently large primes $p$ and every $X\ge p$,
\begin{equation}\label{column}
 p\sum_{p\le N<X} \omega_N f_{N/T_d(N)}(p/N)\le a\log p .
\end{equation}
Set $\ell=\log p$, $R=2c_0\log\ell+2|d|+1$ and $\beta=1/e-c_0/\ell+R/\ell^2$. On the cell $p/(N+1)<x\le p/N$ the floor $\fl{1/x}$ equals $\fl{N/p}$, and the length is exactly $p/(N(N+1))$. Consequently the left side of \eqref{column} is the integral over these cells of the step function with value $(\log N-C) f_{N/T_d(N)}(p/N)$.

For $x\le\ell^{-2}$ this function is at most $4(\ell+\log(1/x)+|C|)$, of integral $O(1/\ell)$. For $x>\ell^{-2}$ we have $\ell\le\log N\le\ell+2\log\ell$. Put $u=T_d(N)x/p$. Then
\[
 1/8\le u\le T_d(N)/N\le\beta,\qquad
 0\le\beta-u\le 2R/\ell^2+1/p.
\]
Indeed $1/\ell-1/\log N\le2\log\ell/\ell^2$ and $1-Nx/p<1/(N+1)$. By monotonicity of the ceiling,
\[
 \log\!\left(\frac{x}{u}\cl{u/x}\right)
 \le\log\!\left(\frac{x}{\beta}\cl{\beta/x}\right)
      +\log(\beta/u)
 \le\log\!\left(\frac{x}{\beta}\cl{\beta/x}\right)+O(R/\ell^2).
\]
This one-sided comparison works even at jumps. Multiplication by the floor and the log weight contributes an integrated error $O((R/\ell)\int_{\ell^{-2}}^1\dd x/x)=o(1)$. The remaining integrand is at most $(\ell-C+\log(1/x)) f_{1/\beta}(x)$, which is nonnegative. Extend its integral to $(0,1]$. Lemma~\ref{derivative} with $h=1-e\beta=a/\ell+o(1/\ell)$ gives
\[
 (\ell-C)I(1/\beta)+J(1/\beta)+o(1)
 =a\ell+b-Ca+o(1)<a\ell.
\]
This proves \eqref{column}.

Suppose that $M(N,T_d)<N$ for every $N\ge N_0$. Apply Theorem~\ref{packing} with $A=4$. For large $N$ the error is at most $N/L^3$, so
\[
 S(N,T_d)\ge\log N!-N\log T_d-N/L^3
 =N\left(\frac aL+\frac{r+o(1)}{L^2}\right),
\]
by Stirling's formula and the expansion of $-\log(1-a/L-ed/L^2)$. Thus for $0<\varepsilon<r-Ca$ and $N_0$ enlarged if necessary, $\omega_NS(N,T_d)\ge (a+\varepsilon/L)/N$. Summing up to $X-1$ gives at least $a\log X+\varepsilon\log\log X-O(1)$. But on interchanging the sums, \eqref{column} gives at most $a\log X+O(1)$. The finitely many small primes contribute $O(1)$ since the summands $f_\alpha$ are bounded and $\sum |\omega_N|<\infty$. For all other primes we may start at $N=p$ because $\omega_N\ge0$ there. This contradiction proves the proposition.
\end{proof}

Take $d=(c_1+d_*)/2$. The gain over the conjectured expression is at least $ec_0^2/(2L^2)$ along an unbounded sequence. This alone rules out both the stated upper bound and equality.

\section{The pointwise estimate on one vertical line}\label{sec:line}
\begin{lem}\label{pnt}
Uniformly for $\alpha=N/T\in[2,4]$,
\[
 \frac{S(N,T)}N=\frac{I(\alpha)}L+\frac{J(\alpha)}{L^2}+O(L^{-3}).
\]
\end{lem}
\begin{proof}
\textit{The analytic estimate.}
Write $Z(s)=(s-1)\zeta(s)$, with $Z(1)=1$, and set
\[
 A(s)=-\frac{Z'(s)}{Z(s)s(s+1)}.
\]
For $1<c\le 3/2$ and every fixed $k\ge0$,
\begin{equation}\label{dec}
 |A^{(k)}(c+it)|\ll_k
 \frac{\log^{9(k+1)}(3+t^2)}{1+t^2}.
\end{equation}
We give the details of the zeta estimate used here, also proved in \cite{CS}. For $U=|t|$ large and $1-1/\log U\le\sigma\le2$, summation up to $\lfloor U\rfloor$ gives $\zeta(\sigma+it)\ll\log U$ and $\zeta'(\sigma+it)\ll\log^2 U$. Indeed the integral tail term is $\lfloor U\rfloor^{1-s}/(s-1)$ and the remainder is $-s\int_{\lfloor U\rfloor}^\infty\{v\}v^{-s-1}\dd v$, which can be differentiated absolutely. Put $\delta=\eta/\log^9 U$ for a small fixed $\eta>0$. The Euler product and $3+4\cos u+\cos 2u\ge0$ give
\[
 1\le \zeta(1+\delta)^3|\zeta(1+\delta+it)|^4
       |\zeta(1+\delta+2it)|.
\]
Thus $|\zeta(1+\delta+it)|\gg\eta^{3/4}/\log^7 U$. Moving horizontally by $2\delta$ costs $O(\eta/\log^7 U)$, so $|\zeta'/\zeta|\ll\log^9 U$ down to $1-\delta$. To the right of $1+\delta$ use the absolutely convergent logarithmic derivative, bounded by $-\zeta'(1+\delta)/\zeta(1+\delta)\ll1/\delta$. For bounded heights use compactness and nonvanishing on $\Re s=1$ (the same product inequality excludes a zero at any fixed $t\ne0$ by letting $\delta\downarrow0$). Cauchy's estimate on a circle of radius $c_2/\log^9(3+t^2)$ for sufficiently small $c_2>0$ gives \eqref{dec}.

Let $\Lambda$ denote the von Mangoldt function. For $x\ge e^2$ take $c=1+1/\log x$. Mellin inversion of $(1-u)_+$ gives the exact identity
\begin{equation}\label{ramp}
 \sum_{m\le x}(x-m)\Lambda(m)-\frac{(x-1)^2}{2}
 =R(x):=\frac{x^{c+1}}{2\pi}\int_{\mathbb R} A(c+it)e^{it\log x}\dd t .
\end{equation}
Indeed $-Z'/Z=-\zeta'/\zeta-1/(s-1)$, and replacing $\Lambda$ by continuous unit density on $[1,\infty)$ gives the subtracted quadratic. The point of the triangular weight is the factor $1/(s(s+1))$. It makes every derivative in \eqref{dec} integrable and kills all boundary terms. Each integration by parts differentiates $A$ and gains $1/\log x$. Since $x^{c+1}=ex^2$, we obtain
\[
 |R(x)|\ll_k x^2/(\log x)^k.
\]

\textit{Applying the estimate to the moving weight.}
Set $H=N/L^{14}$. With $k=29$ we have $|R(x)|\le H^2$ for $\sqrt N\le x\le2N$ eventually. An initial interval ending at $y\in[3H,N]$ has its indicator bracketed by the backward and forward differences, divided by $H$, of $(y-m)_+$ as a function of $y$. This holds for either endpoint convention. By \eqref{ramp} each difference summed against $\Lambda$ contributes $y-1\pm H/2$ plus a difference of two $R$-values divided by $H$. Removing higher prime powers costs $O(\sqrt N L)$ by Chebyshev's bound. For $y<3H$ the same elementary bound on $\sum_{p\le y}\log p$ suffices. Summing these comparisons over the level sets of any decreasing $0\le v\le B$ yields
\[
 \left|\sum_{p\le N}(\log p)v(p/N)-N\int_0^1 v(x)\dd x\right|\ll BH.
\]
Each level costs $O(H)$, and the total height is at most $B$.

Put $z=\max(x,L^{-4})$. The function $f_\alpha(z)$ is the difference of the decreasing functions
\[
 \fl{1/z}\log\big(\alpha\cl{1/(\alpha z)}\big),
 \qquad \fl{1/z}\log(1/z).
\]
Both remain decreasing, nonnegative and $O(L^8)$ after division by $D(x)=\max(L/2,L+\log x)$. Apply the preceding comparison to both quotients. At $x=p/N$ with $p\ge N/L^4$ the denominator cancels $\log p$. Restoring $x$ in place of $z$ costs $O(L^{-4})$ after normalization since $0\le f_\alpha\le4$ and $\log p/D(p/N)\le1$. Hence
\[
 S(N,T)/N=\int_0^1 f_\alpha(x)/D(x)\dd x+O(L^{-4}).
\]
For $u=\log(1/x)$, the error in replacing $1/D(x)$ by $1/L+u/L^2$ is at most $2u^2/L^3$, by division for $u\le L/2$ and directly otherwise. Now $\int_0^1 u^2\dd x=2$.
\end{proof}

\textit{Scope of the argument.}
We have derived the required quantitative estimate directly from a weak zero-free region for $\zeta$. In fact, the argument proves a quantitative prime number theorem. Taking $y=N$ in the ramp comparison gives $\sum_{p\le N}\log p=N+O(N/L^{14})$. The elementary averaging proof in Section~\ref{sec:elementary} avoids this input entirely.

\subsection*{Precision of the expansion}
Theorem~\ref{packing} allows any fixed power of $1/L$ in the packing error. The precision in Theorem~\ref{main} comes from a different step. At $h\asymp 1/L$, Lemma~\ref{derivative} gives remainders $o(h)$ in $I$ and $o(1)$ in $J$, each contributing $o(L^{-2})$ in Lemma~\ref{pnt}. To go further one would need finer estimates for the moving endpoints as well as another term in the prime sum. In particular the summands $g(u/j)/j$ of $H'_+(u)$ jump at $u=j/(ek)$ for positive integers $j,k$. The uniform bound $eu/j^2$ on these summands justifies the right derivative on compact subintervals of $(0,\infty)$, but gives no second-order Taylor estimate at $u=1$.

\section{The second-order coefficient}\label{sec:proof}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $d\in\R$ and put
\[
 T_d=N\left(\frac1e-\frac{c_0}L-\frac d{L^2}\right)=\frac Ne(1-h),
 \qquad h=\frac{ec_0}L+\frac{ed}{L^2}.
\]
Eventually $N/4<T_d<N/2$ and $h>0$. Stirling's formula gives
\begin{align}
 \frac{\log N!}N-\log T_d
 &=-\log(1-h)+O(L/N)\notag\\
 &=\frac{ec_0}L+\frac{ed+e^2c_0^2/2}{L^2}+O_d(L^{-3}).\label{budget}
\end{align}
By Lemmas~\ref{pnt} and \ref{derivative},
\[
 \frac{S(N,T_d)}N=\frac{ec_0}L+
 \frac{ec'_1+ec_0(c''_1-ec_0)+o(1)}{L^2}.
\]
Subtracting the prime sum from the budget and applying Theorem~\ref{packing} with $A=3$ gives
\begin{equation}\label{cross}
 \frac{L^2\log T_d}{N}\big(M(N,T_d)-N\big)
 \longrightarrow e\left(d-c'_1-c_0c''_1+\tfrac32 ec_0^2\right)=e(d-d_*).
\end{equation}
The sign agrees with the decrease of $T_d$ as $d$ increases. For each fixed $\varepsilon>0$ we have
$T_{d_*+\varepsilon}\le t(N)<T_{d_*-\varepsilon}$ eventually. This proves the expansion and $d_*<c_1$ by \eqref{const}.
\end{proof}

\subsection*{The gap above the conjectured value}
Subtracting the conjectured expression in \cite[p.~25]{AC} from Theorem~\ref{main} gives
\[
 \lim_{N\to\infty} L^2\left(\frac{t(N)}N-\frac1e+\frac{c_0}L+\frac{c_1}{L^2}\right)
 =ec_0^2>0.
\]
The upper bound in \cite[(1.8)]{AC} would force the limit superior to be at most zero. The conjectured equality would force a zero limit.

\subsection*{Numerical values.}
The accompanying \texttt{fine.py} evaluates \eqref{const} by fixed-point arithmetic. After $y=1/x$ it splits the integrals at integers and multiples of $e$ up to $2\cdot10^6$ and integrates each piece explicitly. It sums $8\cdot10^6$ terms for $c''_1$. With the tail and rounding bounds in \texttt{Numerics.md}, the resulting enclosures are
\[
 \begin{aligned}
 0.30441901086&<c_0<0.30441901088,\\
 0.75554808604&<c_1<0.75554808610,\\
 0.50364236963&<d_*<0.50364236970.
 \end{aligned}
\]
We use the integral defining $c'_1$ in \cite[(5.2)]{AC}, whose value is approximately $0.370205168$. The decimal in that display is a separate misprint. The proof uses only the exact gap $ec_0^2>0$.

For example, $d_m=(c_1+d_*)/2$ gives a positive limit $e^2c_0^2/2$ in \eqref{cross}. Thus the gain $ec_0^2/(2L^2)$ from Section~\ref{sec:elementary} holds for every sufficiently large $N$.

\subsection*{Why qualitative prime density is insufficient on its own}
At the scale of the second term, even a vanishing relative perturbation can matter. To see this, replace $1/D(x)$ in the proof of Lemma~\ref{pnt} by $(1+\lambda/L)/D(x)$ for a fixed real $\lambda$. The multiplier tends to one. Yet at $T_d$ the coefficient of $L^{-2}$ in the integral increases by $\lambda I(e)=\lambda ec_0$, shifting the balancing value of $d$ by $\lambda c_0$. This observation leaves open the possibility of an elementary proof exploiting more arithmetic structure.

\section{A finite approximation to the optimum}
Put $B_N(T)=\log N!-N\log T-S(N,T)$ and let $\tau_N$ be the largest real $T\in[N/4,N/2]$ for which $B_N(T)\ge0$, whenever such a $T$ exists. A jump in a ceiling can disrupt monotonicity. We use a decreasing majorant to control the last crossing.

\begin{cor}\label{last}
For every fixed $A>0$ and all sufficiently large $N$, $\tau_N$ exists and
\[
 |\tau_N-t(N)|\ll_A N/(\log N)^A .
\]
\end{cor}
\begin{proof}
Write $t=t(N)$ and set $X=N/L^{A+2}$. Let $G_N$ be $B_N$ with only the summands $p>X$ retained in $S$. Each omitted term is at most $N/T\le4$, so $0\le G_N-B_N\le4X$. The sum of the retained multiplicities satisfies
\[
 V=\sum_{X<p\le N}\fl{N/p}\ll N(1+\log(N/X))/\log X=o(N).
\]
Indeed, each dyadic interval $(u,2u]$ contributes $O(N/\log u)$ by the Chebyshev bound. Since the ceilings are nondecreasing, for $N/4\le x\le y\le N/2$ we have
\[
 G_N(y)-G_N(x)\le -(N-V)\log(y/x)\le -(y-x),
\]
using $V\le N/2$ and $\log(y/x)\ge(y-x)/y$.

By Theorem~\ref{packing}, take $D=C_A N/L^A\ge4X$ large enough that
$|B_N(T)-(M(N,T)-N)\log T|\le D$ throughout the interval. By Theorem~\ref{main}, $t-3D$ and $t+1$ are in this interval eventually. Since $M(N,t)\ge N>M(N,t+1)$, we have $G_N(t)\ge-D$ and $G_N(t+1)\le2D$. It follows that $B_N(t-3D)\ge D$ and $B_N(y)<0$ for $y>t+1+2D$ in the interval. Finally $B_N$ is upper semicontinuous, because each ceiling takes its lower value at a jump. Hence the feasible set is compact and its maximum lies in $[t-3D,t+1+2D]$.
\end{proof}

\subsection*{Finite comparisons}
Write $T_c=N(1/e-c_0/L-c/L^2)$ and $d_{\rm eff}=L^2(1/e-c_0/L-\tau_N/N)$. The two expansion columns are rounded to the nearest integer using the defining constants. The second column gives the authors' exact value at $10^4$ \cite{data} and their bounds in \cite[Table~3]{AC} for the remaining rows.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rcrrrr@{}}
\toprule
$N$ & $t(N)$ or its interval & $\tau_N$ & $T_{c_1}$ & $T_{d_*}$ & $d_{\rm eff}$\\
\midrule
$10^4$ & $3\,270$ & $3\,270$ & $3\,259$ & $3\,289$ & $0.6640$\\
$10^6$ & $[342\,505,342\,508]$ & $342\,513$ & $341\,886$ & $343\,206$ & $0.6359$\\
$10^7$ & $[3\,466\,235,3\,466\,247]$ & $3\,466\,260$ & $3\,460\,844$ & $3\,470\,540$ & $0.6148$\\
$9\cdot10^8$ & $[316\,560\,601,316\,560\,702]$ & $316\,560\,764$ & $316\,203\,572$ & $316\,736\,897$ & $0.5868$\\
\bottomrule
\end{tabular}
\end{center}
The $c_1$ approximation is closer in the first two rows and the $d_*$ approximation in the last two. At $9\cdot10^8$ the value $\tau_N$ is 62 above the reported upper bound. Thus $\tau_N$ need not be attainable. Corollary~\ref{last} gives no explicit error at these sizes. The numerical comparisons do not establish the limiting coefficient.

{\small\subsection*{Locating the last crossing}
For these four values of $N$, $W_N=\sum_{p\le N}\fl{N/p}>N$. On each interval $(j,j+1]$ the budget is a constant plus $(W_N-N)\log T$, so its maximum there occurs at the right endpoint. All four $N/2$ are integers. At integer arguments,
\[
 B_N(j+1)-B_N(j)=(W_N-N)\log(1+1/j)
 -\sum_{p\mid j}\fl{N/p}\log(1+p/j).
\]
For $N=9\cdot10^8$, the budget at $316\,560\,762$ and the next three integers is approximately $7.554$, $-0.219$, $0.550$, $-1.495$. The change back to a positive value precludes an ordinary monotone binary search.

Starting at a feasible integer, we scan until the truncated budget is negative with $V<N$, excluding all larger arguments. We bound logarithms by integer arithmetic and evaluate $\log N!$ by Legendre's formula. A second program checks the prime sums directly.

To bound the logarithms, the program first factors out powers of two. For $1\le u\le2$ put $z=(u-1)/(u+1)$. Then
\[
 0\le \log u-2\sum_{j=0}^{20}\frac{z^{2j+1}}{2j+1}
 \le \frac{2z^{43}}{43(1-z^2)}.
\]
The interval calculation allows for rounding at every step. For the last row the scan begins at $316\,560\,400$ and ends at $316\,561\,412$, with cutoff $10^4$ and retained multiplicity $704\,514\,229$. Beyond that endpoint the decreasing majorant is negative.

\par}
\section*{Formal verification}
Lean 4.37.1 verifies Theorems~\ref{main} and~\ref{packing}, Proposition~\ref{frequent}, Lemma~\ref{pnt} and Corollary~\ref{last}. The supplementary archive \cite{supp} contains the proofs, a table matching the statements to Lean declarations, build instructions and the numerical programs. Its proof of the pointwise limit uses the zeta estimates and exact Mellin identity adapted from \cite{CS}. The integration by parts and the application to the factorial weight are proved in the archive. The independent disproof imports none of these analytic modules.

The packing proof in Lean uses $r=\fl{L^{1/32}}$, $j=33(A+2)+1$, $K=2^{r^3}$, $Y=r^j$, $W=Y^4$, $b=r^4$ and truncation order $r$. Rounding up the requested order suffices for real $A$. The checked declarations use only propositional extensionality, classical choice and quotient soundness. The decimal enclosures, finite computations and textual comparisons are separate from the formal proofs.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.


\begin{thebibliography}{9}
\raggedright
\bibitem{AC} B. Alexeev, E. Conway, M. Rosenfeld, A. V. Sutherland, T. Tao, M. Uhr and K. Ventullo,
\emph{Decomposing a factorial into large factors}, \href{https://arxiv.org/abs/2503.20170v4}{arXiv:2503.20170v4}, 3 April 2026.
\bibitem{EG} P. Erd\H{o}s and R. L. Graham, \emph{Old and New Problems and Results in Combinatorial Number Theory}, Monographies de L'Enseignement Math\'ematique, 1980.
\bibitem{Guy} R. K. Guy, \emph{Unsolved Problems in Number Theory}, 3rd ed., Springer, 2004, B22, pp.~122--123.
\bibitem{Tao} T. Tao, \href{https://terrytao.wordpress.com/2025/06/03/decomposing-a-factorial-into-large-factors-second-version/}{\emph{Decomposing a factorial into large factors (second version)}}, What's New, 3 June 2025.
\bibitem{CS} D. Paglieri, with auxiliary results by S. Schlesinger,
\href{https://github.com/cslib-community/cslib-frontier/tree/57deffba5aa1438aa6968467c097315681bf5033/CslibFrontier/Foundations/NumberTheory/DeLaValleePoussinPNT}{\emph{Quantitative prime number theorem}}, Cslib Frontier, revision \texttt{57deffba5a}. Adapted zeta bounds, Mellin inversion and a finite sum comparison included under the original license.
\bibitem{data} B. Alexeev et al., \href{https://github.com/teorth/erdos-guy-selfridge/blob/main/Data/a034258-lpsolve.txt}{\emph{Values of $t(N)$ through $10^4$}}, data accompanying \cite{AC}, last row.
\bibitem{supp} C. M. Hong, \emph{Packing and the second-order term in the Erd\H{o}s--Graham factorial decomposition problem}, supplementary files accompanying this article, 2026. \href{https://doi.org/10.5281/zenodo.25699859}{doi:10.5281/zenodo.25699859}. Lean sources, build log and numerical scripts in \nolinkurl{Packing_and_the_Second-Order_Term_in_Factorial_Decomposition_Lean.zip}.
\end{thebibliography}
\end{document}